\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\usepackage{tikz}
\usetikzlibrary{decorations.pathreplacing}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\title[Right triangles with a given area plus perimeter]{Right triangles with a given area plus perimeter}
\author{Vamshi Jandhyala}
\date{24 December 2026. Preprint v1; not peer reviewed}
\subjclass[2020]{11D09, 11N36, 11N37}
\keywords{Pythagorean triangles, area plus perimeter, square sieve, large sieve, Kloosterman sums, multiplication table}

\begin{document}

\begin{abstract}
A Greek manuscript edited by Heiberg and Zeuthen asks for the right triangle whose area plus perimeter is a given number $A$, and solves the problem for $A=280,270,100,90$ by writing $A$ as the semiperimeter times the inradius plus two. Let $R(A)$ be the number of integer right triangles with area plus perimeter equal to $A$. We prove that almost every attained value is attained once: the number of triangles whose value is shared with another triangle and is at most $X$ is $O(\sqrt X(\log X)^{1-1/500})$, while the total number of triangles with value at most $X$ is $(I/\pi^2)\sqrt X\log X+O(\sqrt X)$ (a variant of the Lambek--Moser count of Pythagorean triangles by area), with $I=\tfrac12 B(\tfrac14,\tfrac12)=2.62205\ldots$. In the other direction an explicit polynomial family shows that at least $(X/7776)^{1/10}-2$ values $A\le X$ have $R(A)\ge2$. A complete enumeration of the $260{,}500{,}604$ triangles with value at most $10^{15}$ finds no value shared by four triangles and $98$ values shared by three.
\end{abstract}

\maketitle

\section{Introduction}

Dickson's \emph{History} records an early Greek manuscript, edited by Heiberg and Zeuthen, which asks for the right triangle whose area plus perimeter is a given number $A$ \cite[Vol.~II, p.~176]{dickson}, \cite{hz}; Heath identifies the source as the Constantinople manuscript from which Sch\"one edited Heron's \emph{Metrica}, its problems now printed as \emph{Geometrica}~24 in Heiberg's edition of Heron, and discusses them \cite[Vol.~II, pp.~444--447]{heath}. The manuscript's solutions for $A=280$, $270$, $100$ and $90$ split $A$ as a product, the semiperimeter $s$ times the inradius $r$ increased by $2$: the area of a right triangle is $rs$, so the condition is
\[
 rs+2s=s(r+2)=A .
\]
For the four values in the manuscript the triangles are $(20,21,29)$, $(9,40,41)$, $(8,15,17)$ and $(9,12,15)$, and in each case there is no other. Two triangles can share a value: $(18,80,82)$ and $(25,60,65)$ both give $900$, and $(39,760,761)$, $(72,429,435)$, $(140,225,265)$ all give $16380$.

For an integer $A\ge1$ let $R(A)$ be the number of integer right triangles, up to swapping the legs, whose area plus perimeter is $A$. The values, with repetitions, are listed in OEIS A105520 and, for primitive triangles, A105521 \cite{oeis}; we found no study of the count $R(A)$. This note asks how often a value is shared. Put
\[
 T(X)=\sum_{A\le X}R(A),\qquad N_j(X)=\#\{A\le X:R(A)=j\},
\]
and
\[
 I=\int_0^1\frac{dx}{\sqrt{x(1-x^2)}}=\tfrac12 B\!\left(\tfrac14,\tfrac12\right)=2.6220575\ldots
\]

\begin{theorem}\label{thm:density}
As $X\to\infty$,
\begin{equation}\label{eq:main}
 \sum_{\substack{A\le X\\ R(A)\ge2}}R(A)\ll \sqrt X(\log X)^{1-1/500},
\end{equation}
and
\[
 T(X)=\frac{I}{\pi^2}\sqrt X\log X+O(\sqrt X).
\]
Consequently $N_1(X)$ and $\#\{A\le X:R(A)\ge1\}$ both equal
\[
 \frac{I}{\pi^2}\sqrt X\log X+O\bigl(\sqrt X(\log X)^{1-1/500}\bigr),\qquad \frac{I}{\pi^2}=0.2656699\ldots
\]
\end{theorem}

The second statement is classical in substance. Lambek and Moser \cite{lm} proved that the number of primitive Pythagorean triangles with area at most $x$ is $c\sqrt x+O(x^{1/3})$ with $c=\Gamma(\frac14)^2/(\sqrt2\,\pi^{5/2})$, and Wild \cite{wild} improved the error term. Summing over scales gives the main term $\frac c2\sqrt X\log X$ for triangles counted by area, and $c/2=I/\pi^2$. Since area plus perimeter differs from the area by a lower-order amount, the main term of $T(X)$ is theirs; Section~\ref{sec:sum} gives a short self-contained proof for the area-plus-perimeter count.

So almost every triangle has a value that no other triangle shares, and almost every attained value is attained once. Theorem~\ref{thm:density} puts no bound on a single $R(A)$. Shared values are nevertheless not rare in the sense of a power of $X$.

\begin{theorem}\label{thm:family}
For every $X\ge1$, at least $(X/7776)^{1/10}-2$ integers $A\le X$ have $R(A)\ge2$.
\end{theorem}

The proof (Section~\ref{sec:family}) is an explicit polynomial identity: scaling any integer right triangle by a suitable polynomial in its own semiperimeter and inradius gives a triangle whose value is shared by a triangle of a second, explicit shape.

The proof of Theorem~\ref{thm:density} is in Sections~\ref{sec:setup} and~\ref{sec:tools}--\ref{sec:sum}. After the parametrisation, a collision between two triangles of the same value means that part of the first triangle's $r+2$ becomes part of the second triangle's $r'+2$, and the second triangle exists only when a certain quadratic expression is a square. When the moved divisor (or its complement) is a little smaller than the square root of $r+2$, we detect the square with a square sieve and bound the resulting character sums with the multiplicative large sieve. When both factors are near the square root, we use an Erd\H{o}s multiplication-table argument (see Ford \cite{ford} for the sharp form of the multiplication-table problem) to show that such factorisations are rare. Figure~\ref{fig:route} shows the split. The external inputs are the Weil bound for character sums, the Weil--Estermann bound for Kloosterman sums, the multiplicative large sieve, Mertens' theorem and the prime number theorem.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node at (0,4.5) {$A=C\cdot k\cdot t$};
 \node at (-3.6,3.5) (T) {$T=a\cdot\beta\cdot\upsilon$};
 \node at (3.6,3.5) (S) {$S=a'\cdot\beta'\cdot\upsilon'$};
 \draw[->] (-0.6,4.25) -- (T.north east);
 \draw[->] (0.6,4.25) -- (S.north west);
 \node[align=center] at (0,2.55) {$a a'=C,\ \beta\beta'=k,\ \upsilon\upsilon'=t$\\[1pt] second triangle iff $D(S,T-2)=\square$};
 \draw[thick] (-5,0) -- (5,0);
 \foreach \x/\l in {-5/1,2/Q,5/\sqrt t} {\draw (\x,0.1)--(\x,-0.1); \node[below] at (\x,-0.1) {$\l$};}
 \node[below] at (0,-0.6) {$u=\min(\upsilon,\upsilon')$};
 \draw[decorate,decoration={brace,amplitude=5pt}] (-5,0.25) -- (2,0.25) node[midway,above=5pt,align=center] {square sieve, character sums,\\ multiplicative large sieve (\S\ref{sec:square}--\S\ref{sec:off})};
 \draw[decorate,decoration={brace,amplitude=5pt}] (2,0.25) -- (5,0.25) node[midway,above=5pt,align=center] {$t=uv$ near $\sqrt t$:\\ rare (\S\ref{sec:near})};
\end{tikzpicture}
\caption{A collision moves a factor of each of $C$, $k$ and $t=r+2$ into the second triangle's $T=r'+2$. The smaller of the two complementary factors of $t$ decides the tool: below $Q=\sqrt N/(\log N)^{10000}$ a square sieve detects the condition that $D(S,T-2)$ is a square; above $Q$ the factorisation itself is rare.}\label{fig:route}
\end{figure}

Section~\ref{sec:comp} reports a complete enumeration to $10^{15}$. No value up to $10^{15}$ is shared by four triangles, and the number shared by three grows slowly; whether $R$ is bounded is open.

\section{The parametrisation}\label{sec:setup}

Every integer right triangle is $k(m^2-n^2,\,2mn,\,m^2+n^2)$ for unique integers $m>n\ge1$, $k\ge1$ with $\gcd(m,n)=1$ and $m-n$ odd. Its semiperimeter and inradius are
\begin{equation}\label{eq:sr}
 s=k\,m(m+n),\qquad r=k\,n(m-n),
\end{equation}
and its area is $rs$. Hence its area plus perimeter is
\begin{equation}\label{eq:A}
 A=s(r+2)=k\,m(m+n)\bigl(k\,n(m-n)+2\bigr).
\end{equation}
Conversely $s$ and $r$ determine the triangle: the legs have sum $s+r$ and product $2rs$, so they are the roots of $x^2-(s+r)x+2rs$, and their difference is the square root of
\begin{equation}\label{eq:D}
 D(s,r)=(s+r)^2-8rs=s^2-6rs+r^2 .
\end{equation}
For a fixed $A$ the inradius determines $s=A/(r+2)$, so distinct triangles with the same value have distinct inradii. In particular, if a triangle with parameters $(s,r)$ has value $A$, a second triangle with the same value gives integers $S,T$ with
\begin{equation}\label{eq:coll}
 ST=s(r+2)=A,\qquad S>0,\qquad T>2,\qquad T\ne r+2,\qquad D(S,T-2)\ \text{a square}.
\end{equation}
For the upper bound we count triples $(m,n,k)$ for which such $S,T$ exist and drop the conditions $\gcd(m,n)=1$ and $m-n$ odd. It is convenient to write $m=n+h$ and
\begin{equation}\label{eq:Cd}
 C=(n+h)(2n+h)=m(m+n),\qquad d=nh=n(m-n),\qquad t=dk+2=r+2,
\end{equation}
so that $s=Ck$ and $A=Ckt$. Note that $D(S,T-2)=0$ is impossible for positive rationals $S$ and $T-2$, since $3\pm\sqrt8$ is irrational.

\section{A polynomial family of collisions}\label{sec:family}

\begin{proposition}\label{prop:family}
Let $(s,r)=(C_0,d_0)$ be the semiperimeter and inradius of an integer right triangle, and put
\[
 N_0=C_0d_0,\qquad p=(N_0+C_0)(N_0-3)+2,\qquad A=(N_0+C_0)(N_0-1)(N_0-2)\,p .
\]
Then the triangle scaled by $p$ and the triangle with parameters $(m,n)=(N_0-2,1)$ scaled by $N_0+C_0$ both have area plus perimeter $A$, and they are different triangles.
\end{proposition}

\begin{proof}
The scaled triangle has $s=pC_0$, $r=pd_0$, so by \eqref{eq:A} its value is $pC_0(pd_0+2)$, and
\[
 C_0(pd_0+2)=N_0p+2C_0=(N_0+C_0)N_0(N_0-3)+2N_0+2C_0=(N_0+C_0)(N_0-1)(N_0-2).
\]
Let the first triangle have parameters $(m_0,n_0,k_0)$. By \eqref{eq:sr}, $N_0=k_0^2\,m_0(m_0+n_0)\,n_0(m_0-n_0)$, and one of $m_0,n_0$ is even, so $N_0$ is even. Also $N_0\ge 6$, as the least case is the triangle $(3,4,5)$ with $C_0=6$, $d_0=1$. So $(m,n)=(N_0-2,1)$ is admissible: $m>n$, $\gcd(m,n)=1$, and $m-n=N_0-3$ is odd. Scaled by $g=N_0+C_0$ it has $s=g(N_0-2)(N_0-1)$ and $r=g(N_0-3)$, so $r+2=p$ and its value is $g(N_0-1)(N_0-2)p=A$. The two triangles have different shapes, since $N_0\ge m_0(m_0+n_0)\,n_0(m_0-n_0)\ge m_0(m_0+1)>m_0+2$, so $m_0\ne N_0-2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family}]
Apply the proposition to the triangles $(3k,4k,5k)$, $k\ge1$, for which $C_0=6k$, $d_0=k$, $N_0=6k^2$. The value is
\begin{align*}
 A_k&=(6k^2+6k)(6k^2-1)(6k^2-2)\bigl((6k^2+6k)(6k^2-3)+2\bigr)\\
 &=7776k^{10}+15552k^9-15552k^7-4968k^6+\cdots,
\end{align*}
and $R(A_k)\ge2$. Each of the four factors is positive and increasing in $k\ge1$, so $A_k$ is strictly increasing and the $A_k$ are distinct. Expanding shows that every coefficient of $7776(k+1)^{10}-A_k$ is positive, so $A_k<7776(k+1)^{10}$. Hence $A_k\le X$ whenever $k+1\le (X/7776)^{1/10}$, and the number of such $k\ge1$ is at least $\lfloor (X/7776)^{1/10}\rfloor-1\ge (X/7776)^{1/10}-2$.
\end{proof}

The proof uses only the scalings of $(3,4,5)$. Proposition~\ref{prop:family} applies to every base triangle, and the remark in Section~\ref{sec:comp} gives further collisions; we have not tried to optimise the exponent $1/10$.

The least member is $A_1=9120$: here $p=38$, and the first triangle is $38\cdot(3,4,5)$, that is $(114,152,190)$, and the second is the shape $(4,1)$, that is $(15,8,17)$, at scale $12$, giving $(180,96,204)$. Indeed both $114\cdot152/2+456$ and $180\cdot96/2+480$ equal $9120$. For the first five members a direct count gives $R(A_k)=2$ exactly.

\section{Three counting tools}\label{sec:tools}

Write $\tau_j(v)$ for the number of ordered factorisations of $v$ into $j$ positive integers, $\tau=\tau_2$, and $\omega_{\mathcal P}(v)$ for the number of primes of a set $\mathcal P$ dividing $v$. Interval endpoints may be real; the length of an interval of integers means its number of integers.

\subsection{Divisor moments}
For positive integers $j,a$,
\begin{equation}\label{eq:tau}
 \sum_{v\le Z}\tau_j(v)^a\ll_{j,a}Z(1+\log Z)^{j^a-1}.
\end{equation}
Indeed $\tau_j(v)^a\le\tau_{j^a}(v)$: both sides are multiplicative, and at a prime power $p^e$ an ordered list of $a$ compositions of $e$ into $j$ parts is the list of one-coordinate marginals of a composition of $e$ into $j^a$ parts indexed by $\{1,\dots,j\}^a$ (match the units of $e$ in order in all $a$ compositions and record the index tuple of each unit). Then \eqref{eq:tau} follows from $\sum_{v\le Z}\tau_\ell(v)\le Z(1+\log Z)^{\ell-1}$, which holds because $\sum_{v\le Z}\tau_\ell(v)=\sum_{w\le Z}\tau_{\ell-1}(w)\lfloor Z/w\rfloor\le Z\sum_{w\le Z}\tau_{\ell-1}(w)/w\le Z\bigl(\sum_{i\le Z}1/i\bigr)^{\ell-1}$. We also use $\tau(uv)\le\tau(u)\tau(v)$, and the injective map $(n,h)\mapsto(n+h,2n+h)$, which with \eqref{eq:tau} gives
\begin{equation}\label{eq:tauC}
 \sum_{n,h\le M}\tau(C)^a\le\sum_{x,y\le 3M}\tau(x)^a\tau(y)^a\ll_a M^2(\log 3M)^{2(2^a-1)} .
\end{equation}

\subsection{Products in a residue class}
For intervals of integers of lengths $U,V$, an integer $f\ge1$ and $a$ with $\gcd(a,f)=1$, the number of $(x,y)$ in the product of the intervals with $xy\equiv a\pmod f$ is
\begin{equation}\label{eq:cong}
 \frac{\varphi(f)}{f^2}UV+O\!\left(\tau(f)^2\log^2(2f)\Bigl(\sqrt f+\frac{U+V}{f}\Bigr)\right).
\end{equation}
For $f=1$ this is clear. Otherwise expand both interval indicators in additive characters modulo $f$. The pair of zero frequencies gives the main term. At frequencies $(i,j)$ with $i,j\ne0$ the complete sum over $x$ with $xy\equiv a$ is a Kloosterman sum $S(i,aj;f)$, of absolute value at most $\tau(f)\gcd(i,j,f)^{1/2}f^{1/2}$ by the Weil--Estermann bound \cite{estermann}, \cite[Corollary~11.12]{ik}; the normalised Fourier coefficient of an interval at frequency $0<|i|\le f/2$ is $O(1/|i|)$, and bounding $\gcd(i,j,f)^{1/2}$ by $\sum_{g\mid(i,j,f)}\sqrt g$ gives a total $O(\tau(f)^2\sqrt f\log^2(2f))$. With exactly one nonzero frequency the complete sum is a Ramanujan sum, of absolute value at most $\gcd(i,f)$ \cite[Theorem~272]{hw}, and $\sum_{1\le i\le f}\gcd(i,f)/i\le\tau(f)(1+\log f)$ gives the remaining error.

\subsection{A moment comparison}
Let $\mathcal P$ be a finite set of primes, all at most $z$, and let $I_p$ ($p\in\mathcal P$) be indicator functions on a finite set. Suppose that for every subset $E\subseteq\mathcal P$ with $|E|\le j$, $j$ even,
\begin{equation}\label{eq:joint}
 \#\{\text{elements with } I_p=1\ \forall p\in E\}=W\prod_{p\in E}\rho_p+O(E_0),\qquad 0\le\rho_p\le1,
\end{equation}
with $W\ge0$ (for $E=\emptyset$ this says that the set has $W+O(E_0)$ elements), and put $\mu=\sum_p\rho_p$. Suppose $\mu\le2.1J$, where $J\ge1$ and $j=2\lfloor J/100\rfloor$. Then for $J$ large
\begin{equation}\label{eq:moment}
 \#\Bigl\{\Bigl|\sum_pI_p-\mu\Bigr|\ge0.4J\Bigr\}\ll We^{-J/100}+(2z)^jE_0 .
\end{equation}
Indeed, expand $(\sum_p(I_p-\rho_p))^j$ and replace powers of each indicator by the indicator. This gives at most $(2z)^j$ products, each with coefficient of absolute value at most $1$, so by \eqref{eq:joint} the sum of the $j$-th power over the set is $W\,\mathbb E Z^j+O((2z)^jE_0)$, where $Z=\sum_p(B_p-\rho_p)$ for independent Bernoulli variables $B_p$ with means $\rho_p$. For these, $\mathbb E e^{\pm Z/10}\le\exp(\mu(e^{1/10}-1-1/10))\le e^{0.012J}$, and for even $j$, $(Z/10)^j/j!\le e^{Z/10}+e^{-Z/10}$, so $\mathbb EZ^j\le2\,j!\,10^je^{0.012J}$. Dividing by $(0.4J)^j$ and using $j!\le(j/2)^j$ for large $j$ gives at most $2\cdot4^{-j}e^{0.012J}\ll e^{-J/100}$, since $j\ge J/50-2$ and $\log 4/50>0.022$. The statement is purely asymptotic: $j$ must be large, so $J=\log\log N$ must be of order several hundred, and Theorem~\ref{thm:density} has content only for astronomically large $X$.

\section{The box lemma}\label{sec:box}

\begin{lemma}\label{lem:box}
Let $M,K\ge1$ and consider the triples $(n,h,k)$ with $1\le n,h\le M$ and $1\le k\le K$. Put
\[
 N=KM^2,\qquad H=\log N,\qquad J=\log H,\qquad \delta=H^{-1/100},
\]
and suppose
\begin{equation}\label{eq:shape}
 \min(K,M)\ge N^{\delta},\qquad \max(K,M)\ge N^{1/3+\delta}.
\end{equation}
Then, uniformly as $N\to\infty$, the number of triples for which integers $S,T$ as in \eqref{eq:coll} exist is $O(NH^{-1/200})$.
\end{lemma}

All implied constants below are absolute, or depend only on the fixed exponents. We use repeatedly that $H^c=N^{o(\delta)}$ for each fixed $c$, so that $N^{-\delta/2}$ beats every power of $H$.

\subsection{Divisors near the square root}\label{sec:near}
Put $B_0=10000$ and $Q=\sqrt N/H^{B_0}$. We show that only $O(NH^{-1/200})$ triples have a factorisation
\begin{equation}\label{eq:near}
 t=uv,\qquad Q<u\le v .
\end{equation}
Let $\mathcal P$ be the set of primes in $(H^2,z]$ with $z=N^{\delta/(1000J)}$. By Mertens' theorem \cite[Theorem~427]{hw},
\[
 \sum_{p\in\mathcal P}\frac1p=\log\log z-\log\log H^2+o(1)=(0.99+o(1))J .
\]
Removing the primes that divide a given positive integer at most $2N$ changes this by $o(1)$: there are $O(H)$ of them, each with reciprocal below $H^{-2}$. Note also $(2z)^j\le N^{\delta/1000}$ for large $N$, with $j=2\lfloor J/100\rfloor$ as in \eqref{eq:moment}.

\emph{Typical triples.} Apply \eqref{eq:moment} to the triples of the box with $I_p=[p\mid nhk+2]$. For a squarefree product $w\le N^{\delta/1000}$ of primes of $\mathcal P$, the condition $w\mid nhk+2$ forces $n,h$ to be units modulo each prime of $w$ and then fixes $k$; each admissible residue triple modulo $w$ is hit $N/w^3$ times up to a relative error $O(w/\min(K,M))$. So \eqref{eq:joint} holds with $W=N$, $\rho_p=(p-1)^2/p^3$, $E_0\ll N^{1-\delta/2}$, and $\mu=(0.99+o(1))J$. Hence, apart from $O(Ne^{-J/100})=O(NH^{-1/100})$ triples, $\omega_{\mathcal P}(t)\le1.5J$.

\emph{Factorised triples.} Now count triples satisfying \eqref{eq:near} and $\omega_{\mathcal P}(t)\le1.5J$. Fix the two of the variables $n,h,k$ whose ranges are shortest (ties broken arbitrarily), and let $F$ be their product, so that
\[
 F\le F_*=N/\max(K,M)\le N^{2/3-\delta}.
\]
Then $t\equiv2\pmod F$, and $t=uv$ determines the third variable. Cover $Q<u\le\sqrt{N+2}$ by $O(J)$ dyadic ranges (the ratio of the endpoints is $O(H^{B_0})$) $U<u\le2U$; then $v\le(F\max(K,M)+2)/U$. If $F$ is odd put $(x,y)=(u,v)$, $f=F$, $a=2$. If $F$ is even, $t$ is even and one of $u,v$ is even; treat the two cases separately (a pair with both entries even is counted twice, which is harmless for an upper bound) and halve the even coordinate and its interval, so that $xy=t/2\equiv1\pmod f$ with $f=F/2$, $a=1$. In both cases $x,y$ run over intervals of lengths $U',V'$ with $U'V'\ll F\max(K,M)$ and $U'+V'\ll\sqrt NH^{B_0}$, and since the primes of $\mathcal P$ are odd, $\omega_{\mathcal P}(xy)=\omega_{\mathcal P}(t)\le1.5J$.

Apply \eqref{eq:moment} to these pairs with $I_p=[p\mid xy]$ for the primes of $\mathcal P$ not dividing $F$. For a product $w$ of at most $j$ of them, inclusion and exclusion over $p\mid x$ or $p\mid y$ writes the joint count as at most $3^j$ terms with $w_1\mid x$, $w_2\mid y$, $w_1,w_2\mid w$; dividing these out keeps the right side of the congruence a unit, and \eqref{eq:cong} gives \eqref{eq:joint} with
\[
 W=\frac{\varphi(f)}{f^2}U'V',\qquad \rho_p=\frac2p-\frac1{p^2},\qquad
 E_0\ll3^j\tau(f)^2H^2\Bigl(\sqrt f+\frac{\sqrt NH^{B_0}}{f}\Bigr).
\]
Here $\mu=(1.98+o(1))J$, so $\omega_{\mathcal P}(xy)\le1.5J$ is a deviation of at least $0.4J$. Since $f\mid F$ and $f\ge F/2$, for each fixed pair $W\le U'V'/f\ll\max(K,M)$, so the main terms sum to $O(Ne^{-J/100})$ over the $F_*$ pairs and to $O(JNe^{-J/100})=O(NH^{-1/200})$ over the dyadic ranges (as $e^{-J/100}=H^{-1/100}$). For the errors, by submultiplicativity, \eqref{eq:tau} and partial summation,
\[
 \sum_{\text{pairs}}\tau(f)^2\ll F_*H^6,\qquad \sum_{\text{pairs}}\frac{\tau(f)^2}{f}\ll H^8,
\]
and the errors total $O(J(2z)^j3^jH^{B_0+10}(F_*^{3/2}+\sqrt N))=O(N^{1-\delta/2})$. This proves the claim.

\subsection{The square test}\label{sec:square}
First, apart from $O(N/H)$ triples, the power of $2$ dividing $t$ is at most $H$. If $2^e$ is the least power of $2$ above $H$, the congruence $dk\equiv-2\pmod{2^e}$ has at most two solutions $k$ modulo $2^e$ for each $d$ (none if $4\mid d$), so it holds for $O(M^2(K/H+1))=O(N/H)$ triples, as $M^2\le N^{1-\delta}$.

Now take a collision \eqref{eq:coll} for the triple $(n,h,k)$. Since $T\mid Ckt$, distributing the exponent of each prime gives $T=a\beta\upsilon$ with $a\mid C$, $\beta\mid k$, $\upsilon\mid t$, and then $S=a'\beta'\upsilon'$ with $aa'=C$, $\beta\beta'=k$, $\upsilon\upsilon'=t$. Let $b=\min(\beta,\beta')$, $l=\max(\beta,\beta')$, $u=\min(\upsilon,\upsilon')$, $v=\max(\upsilon,\upsilon')$. Then $(T,S)$ is one of the four rows
\begin{equation}\label{eq:rows}
\begin{array}{c|cc|c}
 &T&S&\deg P\\\hline
 1&abu&a'lv&4\\
 2&abv&a'lu&2\\
 3&alu&a'bv&2\\
 4&alv&a'bu&4
\end{array}
\end{equation}
By Section~\ref{sec:near} we may assume $u\le Q$, and by the previous paragraph $u=2^eq$ with $2^e\le H$ and $q$ odd, $q\mid dbl+2$. We enlarge to the set of tuples
\begin{equation}\label{eq:tuples}
 n,h\le M,\quad a\mid C,\quad 1\le b\le\sqrt K,\quad 1\le l\le K/b,\quad 2^e\le H,\quad q\le Q\ \text{odd},\quad q\mid dbl+2,
\end{equation}
dropping $b\le l$ and the divisibility of $dbl+2$ by $2^e$, and write formally $v=(dbl+2)/u$. For a fixed row and fixed values of all variables except $l$, let
\[
 P(l)=u^2D(S,T-2)=(uS)^2-6(uS)(uT-2u)+(uT-2u)^2 ,
\]
an integer polynomial in $l$, since $uv=dbl+2$.

\emph{$P$ is squarefree of the stated degree for a genuine collision.} Put $R=T-2$ and $\alpha_\pm=3\pm\sqrt8$, so $D(S,R)=(S-\alpha_+R)(S-\alpha_-R)$ and $\alpha_+\alpha_-=1$. In row~1, $R=abu-2$ is a constant, nonzero because $T>2$, and $S=a'l(dbl+2)/u$ is a quadratic in $l$ with a rational critical value. Each factor $S-\alpha_\pm R$ therefore has two simple roots (a double root would make the irrational number $\alpha_\pm R$ a critical value of $S$), and the two factors have no common root since $\alpha_+R\ne\alpha_-R$. Row~4 is the same with $S=a'bu$ constant and $R$ quadratic, using $S-\alpha_\pm R=-\alpha_\pm(R-\alpha_\mp S)$. In rows~2 and~3, $S$ and $R$ are linear in $l$ with rational coefficients and $R$ has nonzero slope, so each factor $S-\alpha_\pm R$ has degree exactly $1$; the two roots coincide only at a common zero of $S$ and $R$. In row~2 that zero is $l=0$ and needs $ab=u$, which makes $T=abv=uv=t$ identically, excluded by \eqref{eq:coll}. In row~3, $S=a'b(dbl+2)/u$ vanishes at $l=-2/(db)<0$ and $R=alu-2$ at $l=2/(au)>0$.

\emph{The sieve.} Fix a row. Let $\mathcal L$ be the set of primes in $[H^{100},2H^{100}]$, of size $L\gg H^{100}/\log H$ by the prime number theorem. For $p\in\mathcal L$ set $w_p(l)=0$ for all $l$ if $p\mid u$, or if the reduction of $P$ modulo $p$ has lower degree or is not squarefree; otherwise
\[
 w_p(l)=\Bigl(\frac{P(l)}p\Bigr)-\frac1p\sum_{x\bmod p}\Bigl(\frac{P(x)}p\Bigr),
\]
with the Legendre symbol (value $0$ allowed). In the second case $P$ modulo $p$ is not a constant times a square, so the Weil bound \cite{weil}, in the form of \cite[Theorem~11.23]{ik} (see also \cite[Theorem~2C$'$]{schmidt}), makes the subtracted mean at most $3/\sqrt p$. Each $w_p$ is bounded by $2$, has mean zero over $l$ modulo $p$, and depends only on the residues of $a,a',d,b,u,l$ modulo $p$. For a genuine collision, $P(l)=u^2D(S,T-2)$ is the square of a nonzero integer, and only $O(H)$ primes divide $u$, the leading coefficient of $P$, its discriminant or $P(l)$, since all are nonzero integers of size $N^{O(1)}$. At every other prime of $\mathcal L$ the symbol is $1$, so $\sum_pw_p(l)\ge L/2$ for large $N$. Hence the number of collisions in this row is at most
\begin{equation}\label{eq:sieve}
 \frac4{L^2}\sum_{(\ref{eq:tuples})}\Bigl(\sum_{p\in\mathcal L}w_p(l)\Bigr)^2,
\end{equation}
a sum of nonnegative terms in which tuples where $P$ degenerates may be left.

\emph{The diagonal.} The number of tuples \eqref{eq:tuples} is at most $O(\log H)\sum_{n,h,k}\tau(C)\tau(k)\tau(dk+2)\ll NH^{20}$, by Cauchy--Schwarz, \eqref{eq:tauC}, and $\sum_{n,h,k}\tau(nhk+2)^2\le\sum_{i\le N}\tau_3(i)\tau(i+2)^2\ll NH^{12}$ (Cauchy--Schwarz and \eqref{eq:tau} again). The terms $p=p'$ of \eqref{eq:sieve} therefore contribute $O(NH^{20}/L)=O(NH^{-79})$.

\subsection{The off-diagonal terms}\label{sec:off}
Fix distinct $p,p'\in\mathcal L$, put $P_0=pp'\le H^{201}$, fix $e$, and fix residue classes modulo $P_0$ for $a,a',d,b,q$ with $\gcd(q,P_0)=1$ (if $p$ or $p'$ divides $q$, it divides $u$, and then $w_pw_{p'}=0$). In these classes $w_p(l)w_{p'}(l)=g(l)$ for a function $g$ of period $P_0$ with $|g|\le4$ and, by the Chinese remainder theorem, $\sum_{l\bmod P_0}g(l)=0$. Let
\[
 \alpha_\kappa=\sum_{\substack{bl=\kappa,\ b\le\sqrt K\\ b\text{ in its class}}}g(l),\qquad
 \beta_\delta=\#\{(n,h,a):n,h\le M,\ nh=\delta,\ a\mid C,\ a,a',\delta\ \text{in their classes}\},
\]
for $\kappa\le K$ and $\delta\le D_0=M^2$. By \eqref{eq:tau}, \eqref{eq:tauC} and Cauchy--Schwarz,
\begin{equation}\label{eq:norms}
 \|\alpha\|_2^2\ll KH^3,\qquad \|\beta\|_2^2\le\sum_{n,h\le M}\tau(nh)\tau(C)^2\ll D_0H^{18}.
\end{equation}
Since $-2$ is a unit modulo odd $q$, the condition $q\mid\delta\kappa+2$ is detected by Dirichlet characters, and the contribution of the fixed classes to the off-diagonal part of \eqref{eq:sieve} (before the factor $4/L^2$) is
\begin{equation}\label{eq:chars}
 \sum_q\frac1{\varphi(q)}\sum_{\chi\bmod q}\overline{\chi}(-2)\Bigl(\sum_{\kappa\le K}\alpha_\kappa\chi(\kappa)\Bigr)\Bigl(\sum_{\delta\le D_0}\beta_\delta\chi(\delta)\Bigr),
\end{equation}
over odd $q\le Q$ in the fixed class. Write $q=rf$ where $r$ is the conductor of $\chi$, so that $\chi=\chi^*\cdot1_{(\cdot,f)=1}$ with $\chi^*$ primitive modulo $r$.

\emph{Small conductors, $r\le H^{B_0}$.} Expand $\alpha$ over $b$ and $l$, and remove $1_{(l,f)=1}$ by M\"obius inversion over $v\mid f$. With $l=vx$, the function $x\mapsto g(vx)\chi^*(x)$ has period $P_0r$ and, by the Chinese remainder theorem (applicable since $r$ and $v$ divide $q$, which is prime to $P_0$), sum zero over a period: for $r>1$ because $\chi^*$ sums to zero, and for $r=1$ because $v$ is a unit modulo $P_0$. So the first bracket of \eqref{eq:chars} is $O(\sqrt K\tau(q)P_0r)$, while the second is $O(D_0H^9)$. There are at most $r$ characters of conductor $r$, and $1/\varphi(q)\le\tau(q)/q$, so with $\sum_{q\le Q}\tau(q)^3/q\ll H^8$ this part is $O((N/\sqrt K)H^{2B_0+220})$, which is $O(N^{1-\delta/3})$ by \eqref{eq:shape}.

\emph{Large conductors, $r>H^{B_0}$.} We use the multiplicative large sieve \cite{mv}, \cite[Theorem~7.13]{ik},
\[
 \sum_{r\le R'}\frac r{\varphi(r)}\ \sideset{}{^*}\sum_{\chi\bmod r}\Bigl|\sum_{i\le Z}c_i\chi(i)\Bigr|^2\le(Z+R'^2)\sum_{i\le Z}|c_i|^2,
\]
in the weakened form
\[
 \sum_{R<r\le2R}\ \sideset{}{^*}\sum_{\chi^*\bmod r}\Bigl|\sum_{i\le Z}c_i\chi^*(i)\Bigr|^2\ll(Z+R^2)\sum_{i\le Z}|c_i|^2 .
\]
For fixed $f$ and a dyadic range $R<r\le2R$, restrict both coefficient sequences to indices prime to $f$ (this only lowers their norms), take absolute values, and drop the class condition on $rf$, which only enlarges the sum. Since $1/\varphi(rf)\ll H/(Rf)$, Cauchy--Schwarz, the large sieve and \eqref{eq:norms} bound this part by
\[
 \frac{H^{12}}{Rf}\sqrt{N(K+R^2)(D_0+R^2)}
 \ll\frac{NH^{12}}{f}\Bigl(\frac1R+\frac1{\sqrt K}+\frac1{\sqrt{D_0}}+\frac R{\sqrt N}\Bigr),
\]
using $KD_0=N$. Summing over dyadic $R\in[H^{B_0},Q]$ and over $f\le Q$ gives $O(NH^{14-B_0})$, since $K$ and $D_0$ exceed every power of $H$ and $Q/\sqrt N=H^{-B_0}$.

There are at most $P_0^5\le H^{1005}$ choices of classes and $O(\log H)$ of $e$, so each pair $(p,p')$ contributes $O(NH^{1020-B_0})$, and after the factor $4/L^2$ the off-diagonal part of \eqref{eq:sieve} is $O(NH^{-8000})$. With Section~\ref{sec:near} and the diagonal this proves Lemma~\ref{lem:box}.

\section{Proof of Theorem~\ref{thm:density}}\label{sec:sum}

Put $Y=\sqrt X$ and $G=\log Y$. A triangle with value at most $X$ satisfies $k^2Cd\le A\le X$. With $j=\min(n,m-n)$ we have $Cd=m(m+n)\,n(m-n)\ge m^3j/2$, so
\begin{equation}\label{eq:kbound}
 k\le\frac{\sqrt2\,Y}{m^{3/2}\sqrt j},
\end{equation}
and each $j\le m/2$ comes from at most two values of $n$. Summing over $j$, a fixed $m$ carries $O(Y/m)$ triangles. For $m>\sqrt Y$, \eqref{eq:kbound} and $k\ge1$ force $j\le2Y^2/m^3$, so $m$ carries $O(Y^2/m^3)$ triangles, and all $m>\sqrt Y$ together carry $O(Y)$.

\emph{The upper bound \eqref{eq:main}.} The left side of \eqref{eq:main} is the number of triangles of value at most $X$ whose value is shared. Split $m\le\sqrt Y$ into blocks $M/2<m\le M$, $M$ a power of $2$. In a block, the triangles with $j<MG^{-1/250}$ number $O(YG^{-1/500})$ by \eqref{eq:kbound}. The others lie in the box of Lemma~\ref{lem:box} with $n,h\le M$ and
\[
 K=4YG^{1/500}/M^2,\qquad N=4YG^{1/500},\qquad H\sim G .
\]
Writing $M=N^x$, $K=N^{1-2x+o(1)}$ with $0\le x\le\frac12+o(1)$, condition \eqref{eq:shape} fails only for $x$ within $O(\delta)$ of $0$, $\frac13$ or $\frac12$. Consecutive blocks change $x$ by $(\log2)/H$, so $O(1+H^{1-1/100})$ blocks fail; each carries $O(Y)$ triangles. Each of the other $O(G)$ blocks contributes $O(YG^{1/500-1/200})$ by Lemma~\ref{lem:box}. Adding up, the left side of \eqref{eq:main} is
\[
 O\bigl(Y+YG^{1-1/500}+YG^{1-1/100}+YG^{1-3/1000}\bigr)=O\bigl(\sqrt X(\log X)^{1-1/500}\bigr).
\]

\emph{The main term.} For fixed admissible $(m,n)$ the condition $Ck(dk+2)\le X$ is $(dk+1)^2\le1+dX/C$, so the number of scales is
\[
 \Bigl\lfloor\frac{\sqrt{1+dX/C}-1}{d}\Bigr\rfloor=\frac Y{\sqrt{Cd}}+O(1).
\]
There are $O(Y)$ shapes with $m\le\sqrt Y$, and $Cd=m^4x(1-x^2)$ with $x=n/m$, so by the tail estimate
\[
 T(X)=Y\sum_{m\le\sqrt Y}\frac1{m^2}\sum_{\substack{1\le n<m\\ \gcd(m,n)=1,\ m-n\text{ odd}}}\phi\Bigl(\frac nm\Bigr)+O(Y),\qquad \phi(x)=\bigl(x(1-x^2)\bigr)^{-1/2}.
\]
Without the coprimality condition the inner sum is $\frac m2I+O(\sqrt m)$: $\phi$ decreases on $(0,1/\sqrt3]$ and increases on $[1/\sqrt3,1)$, so on each piece the sum over points of spacing $2/m$ lies between neighbouring Riemann sums, which differ by $O(\sqrt m)$ after the cells next to the endpoints are removed, and those cells contribute $O(\sqrt m)$ since $\phi(x)\ll x^{-1/2}+(1-x)^{-1/2}$. A common divisor of $m$ and $n$ with $m-n$ odd is odd, and dividing by it keeps $m-n$ odd, so M\"obius inversion gives, for $Z\ge2$,
\[
 \sum_{m\le Z}\frac1{m^2}\sum_{\substack{1\le n<m\\ \gcd(m,n)=1,\ m-n\text{ odd}}}\phi\Bigl(\frac nm\Bigr)
 =\sum_{\substack{b\le Z\\ b\text{ odd}}}\frac{\mu(b)}{b^2}\Bigl(\frac I2\log\frac Zb+O(1)\Bigr)
 =\frac{4I}{\pi^2}\log Z+O(1),
\]
because $\sum_{b\text{ odd}}\mu(b)b^{-2}=\bigl((1-2^{-2})\zeta(2)\bigr)^{-1}=8/\pi^2$ and $\sum_bb^{-2}\log(2b)$ converges. With $Z=\sqrt Y=X^{1/4}$ this gives $T(X)=(I/\pi^2)\sqrt X\log X+O(\sqrt X)$.

Finally $N_1(X)$ is $T(X)$ minus the left side of \eqref{eq:main}, and the number of attained values lies between $N_1(X)$ and $T(X)$. This proves Theorem~\ref{thm:density}.

\section{Computation and questions}\label{sec:comp}

For each inradius $r$, the triangles with that inradius correspond to factorisations $2r^2=xy$ with $x\le y$, the legs being $x+2r$ and $y+2r$, and the value is $(r+2)(3r+x+y)$. A C program built on this enumerates every triangle with value at most $10^{15}$: there are $260{,}500{,}604$ of them, and the counts of values with $R(A)=1,2,3$ are in Table~\ref{tab:counts}. No value has $R(A)\ge4$. An independent Python program, which enumerates the Euclid parameters $(m,n,k)$ instead, reproduces the table to $10^{9}$.

\begin{table}[h]
\centering
\begin{tabular}{rrrr}
\toprule
$X$ & $N_1(X)$ & $N_2(X)$ & $N_3(X)$\\
\midrule
$10^5$ & 605 & 41 & 2\\
$10^7$ & 10202 & 244 & 7\\
$10^9$ & 142927 & 1030 & 19\\
$10^{11}$ & 1826700 & 3487 & 50\\
$10^{13}$ & 22168363 & 10452 & 80\\
$10^{15}$ & 260444246 & 28032 & 98\\
\bottomrule
\end{tabular}
\caption{Numbers of values $A\le X$ attained by exactly $1$, $2$, $3$ integer right triangles.}\label{tab:counts}
\end{table}

The ratio $N_1(X)/(\sqrt X\log X)$ is still well below $I/\pi^2=0.26567$ at $10^{15}$, as the secondary term predicts: the data fit $N_1(X)=(I/\pi^2)\sqrt X\log X-c\sqrt X$ where $c=c(X)$ decreases slowly, from $0.964$ at $10^{10}$ to $0.940$ at $10^{15}$, in line with the $O(\sqrt X)$ error term; part of this secondary term comes from the term $-c'x^{1/3}$ in the count of primitive triangles by area, conjectured by Lambek and Moser \cite{lm} and proved by Wild \cite{wild}. The number of values with $R(A)=3$ grows by $9,22,14,16,10,8$ per decade from $10^9$ to $10^{15}$.

\begin{remark}
Collisions come from algebraic families, and a naive random model misses them. If one models each divisor $t=r+2$ of $A$ as giving a triangle with probability about $t/A$, the expected number of $A\le X$ with $R(A)\ge2$ is at most a power of $\log X$, which Theorem~\ref{thm:family} contradicts. Already two fixed shapes give infinitely many collisions. Writing $x=d_1k_1+1$, $y=d_2k_2+1$, the equation $C_1k_1(d_1k_1+2)=C_2k_2(d_2k_2+2)$ becomes the conic
\[
 C_1d_2\,x^2-C_2d_1\,y^2=C_1d_2-C_2d_1,
\]
which has the point $(1,1)$; when $C_1C_2d_1d_2$ is not a square its orbit under the automorphisms of the form contains infinitely many points with $x\equiv1\pmod{d_1}$ and $y\equiv1\pmod{d_2}$, of order $\log X$ of them below $X$. For the shapes $(m,n)=(2,1)$ and $(3,2)$ the conic is $4x^2-5y^2=-1$, and its point $(19,17)$ gives $(54,72,90)$ and $(40,96,104)$, both of value $2160$; the next points give $697680$ and $224652960$. For three fixed shapes a triple collision is an integral point on an intersection of two quadrics, generically a curve of genus one, so each choice of three shapes generically gives finitely many by Siegel's theorem. Whether some algebraic family produces infinitely many triple collisions, or collisions of four triangles, we do not know; the census, with $98$ triple values and no quadruple up to $10^{15}$, gives the only evidence.
\end{remark}

Two questions remain open. Is $R(A)=2$ for infinitely many $A$? For the family of Theorem~\ref{thm:family} a direct count gives exactly two triangles for the first five members, but we have no proof for infinitely many. Is $R$ bounded, and is $R(A)\le3$ for every $A$?

\section*{Data availability and AI use}
{\sloppy The enumeration programs, the family check and a Lean formalisation of the identity of Proposition~\ref{prop:family} and, for the family of Theorem~\ref{thm:family}, of the two triangles, the monotonicity of $A_k$ and the bound $A_k<7776(k+1)^{10}$ are in the folder \texttt{right-triangle-area-plus-perimeter} of \url{https://github.com/jvvk/mathematics}. Prepared with AI assistance.\par}


\begin{thebibliography}{99}
\bibitem{dickson} L.~E.~Dickson, \emph{History of the Theory of Numbers}, Vol.~II, Carnegie Institution of Washington, 1920.
\bibitem{estermann} T.~Estermann, On Kloosterman's sum, \emph{Mathematika} \textbf{8} (1961), 83--86, \doi{10.1112/S0025579300002187}.
\bibitem{ford} K.~Ford, The distribution of integers with a divisor in a given interval, \emph{Ann. of Math.} (2) \textbf{168} (2008), 367--433, \doi{10.4007/annals.2008.168.367}.
\bibitem{heath} T.~L.~Heath, \emph{A History of Greek Mathematics}, Vol.~II, Clarendon Press, Oxford, 1921.
\bibitem{hw} G.~H.~Hardy and E.~M.~Wright, \emph{An Introduction to the Theory of Numbers}, 4th ed., Clarendon Press, Oxford, 1960.
\bibitem{hz} J.~L.~Heiberg and H.~G.~Zeuthen, Einige griechische Aufgaben der unbestimmten Analytik, \emph{Bibliotheca Mathematica} (3) \textbf{8} (1907--08), 118--134.
\bibitem{ik} H.~Iwaniec and E.~Kowalski, \emph{Analytic Number Theory}, American Mathematical Society Colloquium Publications~53, 2004.
\bibitem{lm} J.~Lambek and L.~Moser, On the distribution of Pythagorean triangles, \emph{Pacific J. Math.} \textbf{5} (1955), 73--83, \doi{10.2140/pjm.1955.5.73}.
\bibitem{mv} H.~L.~Montgomery and R.~C.~Vaughan, The large sieve, \emph{Mathematika} \textbf{20} (1973), 119--134, \doi{10.1112/S0025579300004708}.
\bibitem{oeis} OEIS Foundation, The On-Line Encyclopedia of Integer Sequences, entries A105520 and A105521 (A.~Wajnberg, 2005), \url{https://oeis.org}.
\bibitem{schmidt} W.~M.~Schmidt, \emph{Equations over Finite Fields: An Elementary Approach}, Lecture Notes in Mathematics~536, Springer, Berlin, 1976.
\bibitem{weil} A.~Weil, On some exponential sums, \emph{Proc. Nat. Acad. Sci. U.S.A.} \textbf{34} (1948), 204--207.
\bibitem{wild} R.~E.~Wild, On the number of primitive Pythagorean triangles with area less than $n$, \emph{Pacific J. Math.} \textbf{5} (1955), 85--91, \doi{10.2140/pjm.1955.5.85}.
\end{thebibliography}
\end{document}